\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\PP}{\mathbb P}
\newcommand{\kk}{\overline{\Q}}
\newcommand{\cO}{\mathcal O}
\newcommand{\U}{\mathbb U}
\newcommand{\PPGL}{\operatorname{PGL}}
\newcommand{\SL}{\operatorname{SL}}
\title{Two local obstructions and algebraic volumes\\on K3 period curves with real multiplication}
\author{Christopher D. Long}
\date{31 December 2026}
\hypersetup{pdftitle={Two local obstructions and algebraic volumes on K3 period curves with real multiplication},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
We classify the ordered pairs of transcendental quadratic spaces over $\mathbb Q(\sqrt2)$ at non-CM jumps to Picard number $16$ on a nonempty open of the twisted dihedral pencil of gabrielov\_cell. Each pair occurs at an analytically dense set of algebraic parameters. Two local square tests characterize the pairs for which both rational trace forms have Witt index one. These include infinitely many distinct similarity types. An extra divisor and the cyclic cover correspondence give a cycle on the cube by a trace of three matrices. On each corresponding K3 period curve we obtain an analytically dense set of non-CM algebraic points satisfying the rational Hodge and number-field Tate conjectures on all powers. This construction uses special points. We explain how earlier results on the ambient quadratic spaces bear on the same conjectures at every period.
\end{abstract}

\section{The period curves and the result}

A K3 surface with real multiplication by a quadratic field and Picard number $16$ has a transcendental space of dimension three over that field. The two real embeddings give two complex volume lines on the cube. Together they define a two-dimensional rational space of Hodge classes. To construct both classes we start with a pencil having a four-dimensional space over the same field. A jump in Picard number supplies the missing divisor. The arithmetic question is which three-dimensional spaces actually occur.

Let $s=\sqrt2$, $E=\Q(s)$ and $e=2+s$. We distinguish the real embedding $\sigma$ with $\sigma(s)>0$ and denote the other by $\sigma'$. A ternary space $W$ over $E$ of signatures $(2,1)$ and $(0,3)$ in this order defines a K3 period curve. For a smooth complex projective K3 surface $S$, write $\NS(S)$ for the N\'eron--Severi group and $\rho(S)$ for its rank. Cohomology without a subscript is Betti cohomology. We use the cup product in degree two. Write $T(S)=\NS(S)_\Q^\perp\subset H^2(S,\Q)$, and fix an algebraic closure $\kk\subset\C$ of $\Q$. Write $q_W=\Tr_{E/\Q}\varphi_W$ for the trace of the bilinear form $\varphi_W$ of $W$, and $W_\nu=W\otimes_{E,\nu}\C$ for either embedding $\nu$. When $T(S)$ has a self-adjoint Hodge action of $E$ and is identified isometrically with $W$ over $E$, with the holomorphic line in $W_\sigma$, its relative volume space is the rational subspace of $T(S)^{\otimes 3}$ whose complexification is
\[
              \bigwedge^3 W_\sigma\oplus\bigwedge^3 W_{\sigma'}
                 \ \subset\ (W_\sigma\oplus W_{\sigma'})^{\otimes3}.
\]
Here exterior powers are embedded by alternation. This rational space is denoted by $\bigwedge_E^3 T(S)$. Indeed the two eigenspaces are defined after extending scalars to $E$, and its nontrivial automorphism interchanges their exterior powers. The two lines have type $(3,3)$, since the respective Hodge numbers in degree two are $(1,1,1)$ and $(0,3,0)$. Algebraicity means membership in the image of the rational cycle class map. We call a Hodge structure CM if its Mumford--Tate group is commutative, and apply this convention to $T(S)$ for a K3 surface. We use the Witt index of a nondegenerate quadratic space to mean the maximum dimension of a totally isotropic subspace over the indicated field. A similarity allows multiplication of the form by a nonzero field element.

\paragraph{Period components.}
Let $\mathbb U$ be the hyperbolic plane and $\Lambda=\mathbb U^3\oplus E_8(-1)^2$ the integral K3 lattice. Fix a rational isometric embedding of the trace space into the K3 lattice $\Lambda_\Q$ and a primitive positive integral polarization vector in the orthogonal complement. The domain consists of oriented positive two-planes in the distinguished real space. Take the group $\operatorname{Res}_{E/\Q}\SO(W)$ acting trivially on the rational complement and compatible sufficiently small congruence levels. By a period component we mean a connected component of the resulting Shimura curve restricted to the nonempty polarized K3 open. We use the rational space specified by the embedding, or its transported copy under change of level. The K3 period map at oriented full level $n\ge3$ is an open immersion over $\Q$ \cite[Theorem~5.13]{taelman}. The inclusion into the special orthogonal group fixing the polarization gives a morphism of Shimura data, with weight-zero Hodge structures on $H^2(1)$. Indeed the Hodge circle rotates the positive plane and acts trivially on its complement. The only noncompact factor of the source is the distinguished one, and the adjoint group is $\Q$-simple. Functoriality of canonical models gives algebraic maps over $\kk$ at compatible levels \cite[Remark~13.8 and \S14]{milne}. In a component described by a finite adelic representative, the rational spaces are identified using the corresponding marked rational lattice. We consider only components meeting the polarized open.

These choices exist. Split six hyperbolic planes off $\Lambda_\Q\perp(-q_W)$ by Meyer's theorem and apply Witt cancellation \cite[Corollaries~1.42 and~6.3]{sp}. Indeed the initial signature is $(7,21)$, so before the sixth step both signs still occur and the dimension exceeds four. Comparing with $q_W\perp(-q_W)\simeq\U^6$ gives the embedding. In the complement of the trace space, of signature $(1,15)$, local finiteness of root hyperplanes permits a rational positive vector perpendicular to no root there. Roots are integral vectors of square $-2$. Clear denominators and take the primitive generator. No other root is perpendicular to the whole domain, since a nonzero $E$-vector has nonzero distinguished component. Avoid the remaining countably many proper root loci and use period surjectivity and choice of chamber \cite[Chapter~6, Theorem~3.1 and Chapter~8, Proposition~5.5]{huy}. The polarized open in any such component omits at most finitely many points.

\begin{theorem}\label{main}
For every prime $p\equiv7\pmod{24}$ there is a ternary space $W_p$ of these signatures with the following properties.
\begin{enumerate}
\item The trace of $W_p$ has Witt index one at $3$ and the trace of $eW_p$ has Witt index one at $2$. Both have rational Witt index one. Both ternary forms are anisotropic at one of the two primes over $p$. Different $p$ give distinct similarity types over $E$.
\item On each period component for $W_p$ or $eW_p$ there is a countable analytically dense set of $\kk$-points with Picard number $16$, the indicated transcendental space, $\End_{\rm Hdg} T(S)=E$ and algebraic relative volume space $\bigwedge^3_E T(S)$ in $H^6(S^3,\Q)$.
\item At these points rational Hodge holds on every power. For any number field model, rational Tate holds on every power over every finite extension at every prime.
\end{enumerate}
Here rational Hodge means that rational classes of type $(r,r)$ in degree $2r$ are algebraic in all codimensions $r$. Rational Tate means surjectivity of the $\Q_\ell$-linear cycle class map onto the Galois invariants in $H^{2r}_{\text{\rmfamily\'et}}(S^n_{\bar K},\Q_\ell(r))$ in every codimension $r$, for the indicated fields $K$. For $p=7$ one may take
\begin{equation}\label{seven}
   W_7=(3+s)\langle 1+s,15+12s,-(1+s)(15+12s)\rangle_E .
\end{equation}
\end{theorem}

The two local conditions rule out the direct Witt-index-two criterion of \cite[Theorem~5.11]{fl} and a transfer to that criterion by the multiplier $e$ as in \cite[Theorem~C]{jump}. Indeed a six-space in $\mathbb U^3\oplus\langle-h\rangle$ meets a totally isotropic three-space in dimension at least two. Scaling by $e^{-1}$ is equivalent to scaling by $e$ up to squares. Our construction gives individual fibres. It supplies neither an equation for a distinguished non-CM point nor a cycle at a very general point.

\paragraph{Comparison with the ambient quadratic loci.}
The rational spaces $L_+$ and $L_-$ of Lemma~\ref{match} are respectively
\[
 V_3=\U^2\perp\langle-1,-1,-3,-3\rangle,\qquad
 V_2=\U^2\perp\langle-1,-1,-1,-1\rangle .
\]
Indeed both displayed forms have square determinant and signature $(2,6)$. Away from $2,3$ they are split by unimodularity. At $3$ the four negative entries of $V_3$ give two anisotropic binary residue forms, while $V_2$ is split. Reciprocity determines the remaining invariants at $2$, so Lemma~\ref{match} and Hasse--Minkowski give the identifications. Also the last four entries of $V_3$ give $A_2(-1)^2$ over $\Q$, by diagonalizing each copy as $\langle-2,-6\rangle$ and taking sums and differences in each equal pair.

At every period in Theorem~\ref{main} or Proposition~\ref{classes}, the rational perpendicular of the marked ternary trace space consists of divisor classes by Lefschetz $(1,1)$. Hence $T(S)$ embeds isometrically in that trace space and thus in $V_3$ or $V_2$, even when the Picard number increases. For $V_2$, OpenAI \cite[Theorem~1.2]{oa} states rational Hodge on all powers, as well as a generalized Hodge assertion. See also Pineda Montoya and Men{\dj}u\v si\'c \cite[Theorem~12.1 and Corollary~15.2]{pm} for the ordinary assertion. For $V_3$, lelong\_ridge \cite[Theorems~A and~B]{ridge} gives a second construction and states the Hodge conclusion conditional on specified inputs from \cite{oa}. For the corresponding rank-six embedding tests see \cite[Corollary~3.4]{ridge} and \cite[Proposition~4.1]{census}.

Applied here, those Hodge assertions would cover every period of the respective curves. For number field models, the Mumford--Tate and descent argument at the end of the proof of Theorem~\ref{main} would then give rational Tate. We do not use the ambient Hodge assertions in our proof. The questions addressed here are which pairs actually occur on the pencil, where they occur, and how to construct the cubic directly there. A change of polarization can also raise the Witt index. For the distinction between the resulting Kuga--Satake isogeny and an algebraic correspondence on the K3 surfaces see \cite[Lemma~4.1, Proposition~4.2 and Corollary~4.3]{rescale}.

\paragraph{Prior work and the scope of the result.}
Van Geemen and Sch\"utt use Dickson polynomials and dihedral covers to construct real multiplication \cite[\S4]{vgs}. For a pair over $\Q(\sqrt5)$, \cite[\S1]{opp} uses an algebraic correspondence to pass from index one to index two. For $\Q(\sqrt2)$ see \cite[Theorems~A and~C]{hecke} for a surface and transport by similarities. In the two-sided test of \cite[Theorem~A]{two} the two ambient trace spaces have the \emph{same} exceptional finite place, and at most one partner has index one. The same paper, Theorem~B(4) and \S6.5, already prescribes a totally positive square class and proves density of the corresponding Noether--Lefschetz curves in a two-parameter family. Here one must intersect a \emph{one}-parameter image at non-CM points, and the two exceptional places differ. We use the twisted dihedral surfaces and correspondences of \cite[Theorems~3 and~4]{pair}, including its calculation of the four-dimensional $E$-space.

The determinant criteria in \cite[Theorem~A]{tprod} and \cite[\S5]{outer} use tensor products of rank-two factors. For the pencil used here, \cite[Theorem~A, Family~1A and \S3.3]{roof} already states all-powers Hodge, including at Picard jumps. Its proof contracts a specialized fourth exterior power with a divisor. We rederive the required part of the cyclic cover construction of \cite[Proposition~2.1]{roof} and construct the cubic directly on a jump fibre in Lemma~\ref{trace}. This argument uses no specialization of a determinant on a fourth power.

The question in \cite[\S7.2(2)]{pair} concerns geometric occurrence of simultaneous index one. Corollary~\ref{secondseven} realizes the specific splitting there. Proposition~\ref{classes} classifies the ordered pairs up to $E$-isometry for the fixed actions and gives the converse local test. The parameter is a totally positive square class $a$ in $E$, with $N_{E/\Q}$ denoting the field norm. The two conditions are that $-2N_{E/\Q}(a)$ be square at $3$ and $-N_{E/\Q}(a)$ be square at $2$. We do not prescribe an integral marking.

There are two uses of density. First we intersect the source pencil with translates of a prescribed divisor condition. For general results on density of Hodge loci of a given type see \cite[Theorem~1.9]{ku}. Here the expected intersection dimension is zero. We prove transversality directly and use the Andr\'e--Oort theorem to exclude CM points on a suitable disc. Second we transport one resulting surface along a rational orthogonal orbit on the target curve, using rational approximation as in \cite[Lemma~6.2 and Proposition~10.1]{sal} and \cite[\S5.1]{jump}. Section~\ref{limit} exhibits a space inaccessible to this transfer.

\section{Two elliptic surfaces}\label{surfaces}

Let $t$ vary with $\tau=t(1-t)$ and $\tau\ne0,1/4$. Write $D(z)=z^4-4z^2+2$. For $F_\pm(z)=2\pm D(z)$ consider the minimal elliptic surfaces
\begin{equation}\label{ell}
      Y_\pm:\quad y^2=(z+2)\big(x^3-3\tau F_\pm(z)x+2\tau F_\pm(z)\big).
\end{equation}
This is \cite[(1.14)--(1.15)]{pair} with $(a_1,b_1)=(-3\tau,2\tau)$ and parameter $-27b_1^2/(4a_1^3)=1/\tau$. In particular the plus surface is Family~1A of \cite[\S2.1]{roof}. The identity $2+D(z)=(z^2-2)^2$ fixes the sign convention.

Work over a nonempty Zariski open of the parameter line over $\kk$. Whenever needed we take a connected finite cover and shrink the open so that the cover is \'etale. This allows roots, labels for the fibre components and level structures. Smooth projective models and the graphs used below may be constructed on the geometric generic fibre, defined over a finite extension and spread out after shrinking, using resolution in characteristic zero. We retain the same notation after these changes. Full cohomology markings are local on simply connected analytic discs. Correspondences have rational coefficients unless otherwise specified. Their actions are horizontal on the smooth open by functoriality of cycle classes. We take a common open for the finitely many such constructions. It is independent of the prime $p$ and of the line used to specify a jump. Density on a finite cover gives density below since the maps are open and surjective on this open.

\begin{lemma}\label{lattice}
These are K3 surfaces. The fibre, zero section and fibre components give rational sublattices
\[
 N_+=\U\oplus D_4(-1)^2\oplus A_2(-1)^2,\qquad
 N_-=\U\oplus E_6(-1)\oplus D_4(-1)\oplus A_2(-1).
\]
Write $L_\pm=N_\pm^\perp$ inside rational $H^2$. On each transcendental space $s$ acts by a self-adjoint integral correspondence. There is an algebraic Hodge isomorphism from $T(Y_+)$ to $T(Y_-)$, with adjoint composite $2+s$.
\end{lemma}
\begin{proof}
With coordinates $(z+2)x,(z+2)y$ the Weierstrass coefficients are $-3\tau(z+2)^2F_\pm$ and $2\tau(z+2)^3F_\pm$. The discriminant is proportional to $(z+2)^6F_\pm^2(\tau F_\pm-1)$. Use the degree $8,12$ coefficient bounds at infinity. The following are the orders of the two coefficients and discriminant, with the usual Kodaira types \cite[Table~1, \S6.4 and Theorem~6.8]{elliptic}.
\[
\begin{array}{ccll}
 & z & \text{orders}&\text{type}\\ \hline
 + & -2,\ \infty & (2,3,6),\ (2,5,6)& I_0^*,\ I_0^*\\
 + & \pm\sqrt2 & (2,2,4)& {\rm IV}\\
 - & -2,\ \infty & (3,4,8),\ (2,5,6)& {\rm IV}^*,\ I_0^*\\
 - & 0,\ 2 & (2,2,4),\ (1,1,2)&{\rm IV},\ {\rm II}
\end{array}
\]
For either sign the roots of $\tau F_\pm=1$ give four distinct nodal fibres, since the finite critical values of $F_\pm$ are $0,4$. The equations are minimal at every point with fundamental line $\cO_{\PP^1}(2)$. The canonical bundle formula with section gives trivial canonical line and $R^1 f_*\cO=\cO_{\PP^1}(-2)$ for the elliptic fibration $f$, so $H^1(\cO)=0$. This gives K3 surfaces. The fibre and zero section span a hyperbolic plane. Components disjoint from the zero section give the displayed root lattices. The forms $\omega_\pm=dx\wedge dz/y$ generate the holomorphic two-forms, by the Weierstrass coordinates above.

For either sign use $h=s$ for a self-correspondence, and use $h=\sqrt{2+s}$ for the correspondence changing signs. Put $c=h^2-2$. In these respective cases take
\begin{equation}\label{conic}
       z'^2-czz'+z^2=4-c^2,\qquad x'=x,\qquad
       y'=\frac{h^2+z+z'}{h(z+2)}\,y.
\end{equation}
The equation gives $D(z')=D(z)$ or $-D(z)$ respectively, and $(h^2+z+z')^2=h^2(z+2)(z'+2)$. Both cycles are symmetric under transposition with the indicated source and target exchanged. The trace of the pulled-back form $dx\wedge dz'/y'$ is $h\,dx\wedge dz/y$. Indeed the product of $h^2+z+z'$ over the two roots equals $h^2(z+2)(z+c)$ and the sum of the two factors equals $h^2(z+2)$. Logarithmic differentiation of the product gives $1/(z+2)+1/(z+c)$. Subtracting the sum of the reciprocals removes $1/(z+c)$ and gives the formula.

Use the closures of the incidence cycles, summing both branches over the general point. Recall that $T(S)$ is simple. A rational Hodge substructure missing $H^{2,0}$ is of type $(1,1)$ and hence zero in $T(S)$ by Lefschetz $(1,1)$. Otherwise its orthogonal complement has this property, and the polarization gives a direct sum. Thus a rational Hodge map from $T(S)$ vanishing on its holomorphic line is zero. The cycles take transcendental cohomology to transcendental cohomology since the projection to the divisor space kills that line. Write $r_\pm$ for the self-correspondences and $f$ for the cross map from plus to minus. The trace calculation in both directions gives
\[
 r_\pm^2=2,\qquad f^t f=2+r_+,\qquad f f^t=2+r_-,
             \qquad f r_+=r_- f .
\]
Thus $f$ is an isomorphism there, with algebraic inverse $(2-r_+)f^t/2$. These correspondences are those of \cite[\S5]{pair}. The cycle for $r_\pm$ acts integrally on $H^2$ since its coefficients are integral, independently of the field of definition of its equations.
\end{proof}

\section{The map to a product of curves}\label{product}

We use $\zeta_n=\exp(2\pi i/n)$. A correspondence acts by pullback from the source, intersection with its cycle and pushforward to the target. Transposition is adjoint for Poincar\'e duality. We give details of the map to specify its effect on periods. Take the smooth model
\[
 C_t:\quad y^{24}=x^{22}(1-x)^3(1-tx)^{14}.
\]
For a unit $j$ modulo $24$ let $V_j$ be the rank-two summand of $H^1(C_t,\C)$ on which $y\mapsto\zeta_{24} y$ acts by $\zeta_{24}^{-j}$. The branch exponents, including infinity, are $22,3,14,9$ modulo $24$. They generate $\Z/24$, so the cover is connected. A primitive character has no invariants under inertia at any puncture. Thus removing the ramification fibres changes no primitive part of $H^1$, since the contribution from the removed points has no such character. On the four-punctured sphere the corresponding rank-one local system has Euler characteristic $-2$ and vanishing $H^0$ and $H^2$. This gives the asserted rank. The relevant holomorphic differentials for $j=1,7$ are
\[
   \omega_j=\frac{dx}{x^{A_j}(1-x)^{B_j}(1-tx)^{C_j}},
   \qquad (A_j,B_j,C_j)=\tfrac1{24}
       \begin{cases}(22,3,14)&j=1,\\ (10,21,2)&j=7.\end{cases}
\]
The fractional notation uses the function $y^j$ with integral powers removed. For $j=7$ the denominator is $y^7/(x^6(1-tx)^4)$. Let $r_i$ be the least positive residue of $j e_i$ modulo $24$ for the finite exponents $e_i=22,3,14$ and put $d_i=\gcd(e_i,24)$. The order at a point above the corresponding finite branch value is $(24-r_i)/d_i-1$. At infinity the ramification index is eight and the order is $8(A_j+B_j+C_j-1)-1$, respectively $4$ and $2$. The same test for $-1,-7$ gives regular forms with triples $(2,21,10)/24$ and $(14,3,22)/24$. Thus $V_1$ and $V_7$ each have Hodge numbers $(1,1)$ by conjugation and the rank calculation.

\begin{lemma}\label{map}
After finite base change there is an algebraic correspondence from $Y_+$ to $C_t\times C_t$ whose projection to $V_1\otimes V_7$ takes the holomorphic line nontrivially to $\C\cdot(\omega_1\otimes\omega_7)$.
\end{lemma}
\begin{proof}
We check the construction of \cite[\S2.1]{roof}. Put $\ell_i=1-x_i$, $b_i=1-tx_i$, $U=\ell_1/\ell_2$, $R=x_1x_2/(b_1b_2)$, $Q=x_2 b_1$. On the quotient of $C_t^2$ by the subgroup $\{(\zeta,\zeta^{-7}):\zeta\in\mu_{24}\}$, write $\omega_1\boxtimes\omega_7=dx_1\wedge dx_2/Z_0$. In fact $Z_0=y_1y_2^7/(x_2^6 b_2^4)$. Its character has kernel exactly the order-$24$ subgroup indicated above. The two independent cyclic covers on the two coordinates give group $\mu_{24}^2$, hence $Z_0$ generates the quotient field over $\C(x_1,x_2)$. The equation is
\[
                 Z_0^{24}=(x_1\ell_2)^{24} U^3 R^{-2} Q^{12}.
\]
Eliminate $x_1=1-U+Ux_2$ in the equation for $R$. The quadratic in $x_2$ has discriminant
\[
       \Delta=(1-U)^2(1+\tau R)^2+4RU .
\]
Choose the sign of $S=\sqrt\Delta$ corresponding to the quadratic root with numerator $-B+S$ for middle coefficient $B$ in $x_1x_2-R b_1b_2$. Direct substitution gives
\begin{equation}\label{root}
 2R b_1=x_2((1-U)(1+\tau R)+S),\qquad
 \det\frac{\partial(U,R)}{\partial(x_1,x_2)}
          =-\frac{S}{\ell_2 b_1 b_2}.
\end{equation}

Take $\lambda^3=\tau$, $U=-u^4$, $R=v^6$, $A=u^2+u^{-2}$ and $M=A(1+\tau v^6)$. Use the surface with
\[
       w_\pm^2=uv(M\pm2v^3),\qquad S=(u/v) w_+w_- .
\]
These are independent quadratic extensions as the two factors have disjoint simple zeros for general $v$. Then $S^2=\Delta$. With $\epsilon=\zeta_{16}$ the required root is
\[
      Z_0=\ell_2 b_1 b_2\,\epsilon\,
                     \frac{v^2u}{2}(w_++w_-).
\]
Indeed $(w_++w_-)^2=2(v/u)(u^2 M+S)$, so \eqref{root} and $\epsilon^{24}=-1$ give the displayed power equation. We also have a map to $Y_+$ by
\begin{equation}\label{maps}
 z=u+u^{-1},\quad x=A(\lambda^2 v+\lambda/v),\quad
 y=\lambda^{3/2}v^{-2} A(1+u^{-1}) w_+ .
\end{equation}
Substitution gives \eqref{ell}. The map to the cyclic quotient is dominant since $U,R$ are independent, and both $x_1,x_2$ are recovered using \eqref{root}. For \eqref{maps}, $z$ determines $u$ up to inversion, then $x$ determines $v$ up to two choices, and $y$ fixes $w_+$, leaving the sign of $w_-$. Hence the field extension has degree at most eight and is finite, giving dominance. Eight distinct automorphisms over $Y_+$ are generated by changing the sign of $w_-$ and the inversions
\[
  (u,w_\pm)\mapsto(u^{-1},u^{-1} w_\pm),\qquad
  (v,w_\pm)\mapsto(\lambda^{-1}v^{-1},\lambda^{-2} v^{-4}w_\pm).
\]

For the differential calculation use $dU\wedge dR=-24u^3v^5\,du\wedge dv$, $S=(u/v)w_+w_-$ and $w_+^2-w_-^2=4uv^4$. By \eqref{root} the pulled-back product form is
\[
       \frac{12}{\epsilon}\left(\frac1{w_-}-\frac1{w_+}\right)du\wedge dv .
\]
Let $H$ denote the surface with coordinates $u,v,w_+,w_-$ and $\pi$ the map \eqref{maps}. The sign change kills the first term in the average. The two inversions multiply $du\wedge dv/w_+$ by $-u^{-1}$ and $-\lambda v^2$, respectively. In particular
\[
 \pi^*\omega_+
 =\lambda^{-1/2}(1-u^{-1})(1-\lambda v^2)\frac{du\wedge dv}{w_+}
 =4\lambda^{-1/2}\operatorname{Avg}\left(\frac{du\wedge dv}{w_+}\right).
\]
Here the square root is chosen consistently with $y$ in \eqref{maps}. Thus the average of the product form is $-3\lambda^{1/2}\epsilon^{-1}\pi^*\omega_+$. For the order $dx\wedge dz$ this corrects the intermediate sign in the proof of \cite[Proposition~2.1]{roof} and agrees with its stated ratio.

Use the full generic fibre product of $H$ with $C_t^2$ over the cyclic quotient. It is finite \'etale of total degree $24$ over the generic point of $H$, possibly disconnected. Resolve the closures of all dominating components and sum their fundamental cycles pushed to $C_t^2\times Y_+$ with the proper pushforward multiplicities. Call this correspondence $\Psi$. On a dense smooth open the action on top forms is field trace summed over these components, hence gives the global identity
\begin{equation}\label{transfer}
 \Psi_*(\omega_1\boxtimes\omega_7)
       =24\cdot8\cdot(-3\lambda^{1/2}/\epsilon)\,\omega_+ .
\end{equation}
Indeed the product form descends to the quotient and the trace through $\pi$ is eight times its average. Equality on the dense open suffices for holomorphic forms. Let $\Gamma={}^t\Psi$. The cup pairing of $\Gamma_*\omega_+$ with $\overline{\omega_1\boxtimes\omega_7}$ is nonzero by \eqref{transfer}, rationality of the correspondence and the nonzero norm of $\omega_+$. Only the character pair $(1,7)$ contributes to this pairing. Its holomorphic space is one-dimensional by the regularity calculation. This proves the lemma.
\end{proof}

\section{Monodromy and contact}

\begin{lemma}\label{mon}
Over a connected finite cover, $L_+\otimes\C$ identifies as a variation of Hodge structures with
\begin{equation}\label{tensors}
             (V_1\otimes V_7)\ \oplus\ (V_5\otimes V_{11})
\end{equation}
via the projections of the correspondence of Lemma~\ref{map}. Both summands are irreducible and inequivalent even after further finite covers. The very general transcendental spaces are $L_\pm$. The eigenspaces of $E$ on $L_+$ are the two displayed blocks, in distinguished order.
\end{lemma}
\begin{proof}
The elementary calculation below also gives the contact estimate we need. A period on the interval from $0$ to $1$ is, up to a nonzero factor, the Euler integral for the Gauss equation with parameters
\[
        \alpha=C_j,\qquad\beta=1-A_j,\qquad
        \gamma=2-A_j-B_j .
\]
Start with real $0<t<1$. If $\delta$ is a lift of the interval, apply $(1-g_0)(1-g_1)$ to $\delta$ for the two inertia generators. Since they commute and fix the respective endpoints this gives a closed cycle. The integral is multiplied by two nonzero character differences. Expanding $(1-tx)^{-C_j}$ and integrating term by term for $|t|<1$ gives the Gauss recurrence. Its equation is
\[
 t(1-t)f''+[\gamma-(1+\alpha+\beta)t] f'-\alpha\beta f=0 .
\]
At $0,1,\infty$ the exponent differences up to sign are $(1,7,12)/24$ for $j=1$ and $(7,1,12)/24$ for $j=7$. A common invariant line would allow upper triangular local matrices. Their eigenvalue ratios would multiply to one, impossible since no signed sum of $1,7,12$ vanishes modulo $24$. Thus analytic continuations of the nonzero interval period span the two-dimensional solution space. They are periods of the same eigendifferential over continued cycles. The relevant homology has dimension two, so we have the full period system. Dualizing does not affect the unordered ratios. These projective orders and the action at $0$ on the conjugate systems follow by cyclotomic conjugation of the topological monodromy.

For the two noncompact factors compare \cite[Lemma~3.1]{roof}. We give the argument for all four factors to control both embeddings and later finite covers. Compute first on the full three-punctured parameter line for $C_t$. Each projective group is Zariski dense in $\PPGL_2$. A proper infinite algebraic subgroup fixes a point or an unordered pair. Indeed its positive-dimensional identity component is conjugate to a torus, a unipotent subgroup or a Borel subgroup by the proper Lie subalgebras of $\mathfrak{sl}_2$. The whole group permutes the fixed points of that component. The latter case would put the first two generators, of order 24, in a common torus. This reasoning also excludes finite dihedral groups. To see the finite alternatives directly, a finite subgroup is conjugate into $\mathrm{PU}(2)$ by averaging a Hermitian form on its finite inverse image in $\SL_2$. Count the pairs consisting of a nonidentity rotation and a fixed point on the sphere. For a group of order $n$ the exceptional orbits with stabilizer orders $m_i>1$ satisfy $\sum_i(1-1/m_i)=2-2/n$. Two orbits force both points to be fixed by the group. With three orbits the largest $m_i$ is at least $24$, so the other two must both be $2$ and the largest is $n/2$, giving an invariant pair. No other orbit count is possible here. The four projective representations for $1,5,7,11$ are pairwise distinct under conjugation since the ratios at zero are $\zeta_{24}^{\pm j}$. The joint Zariski closure is the product. Indeed the Lie algebra of the identity component surjects onto each simple factor. Its solvable radical maps to zero in every factor, so it is semisimple. Exactly one simple ideal maps isomorphically onto each factor, since distinct ideals commute. A proper subalgebra would therefore identify two factors by an automorphism. The full group would then normalize the graph in that pair, which equals its own normalizer since $\PPGL_2$ is centreless. All its complex algebraic automorphisms are inner. This contradicts the ratios. Removing more points gives a surjection on fundamental groups and a connected finite \'etale cover gives a subgroup of finite index. Neither changes the identity component of the closure. The derived Lie algebra in the four linear factors therefore contains the product of their $\mathfrak{sl}_2$ algebras. Indeed it projects onto the projective Lie algebra and each commutator is traceless. Thus the connected closure contains the product of the four $\SL_2$ actions.

By Lemma~\ref{map} the projected map onto the first block is nonzero, hence onto, and vanishes on the finite-monodromy divisor system $N_+$. Conjugating the character idempotents by $5$ gives the same conclusion for the second block since $5\cdot7\equiv11\bmod24$. The underlying correspondence has rational coefficients. Inequivalence gives simultaneous surjectivity, and the dimensions agree. The image of $L_+$ is therefore \eqref{tensors}. The kernels on $L_+\otimes\C$ of the two projections are the two irreducible summands. They are interchanged by $\zeta_{24}\mapsto\zeta_{24}^5$ in rational flat bases. A nonzero proper submodule would have to be one of these kernels by inequivalence, so cannot be rational, even after finite cover. For the comparison with the generic transcendental space see also \cite[Lemma~3.2]{roof}. The very general divisor space in $L_+$ is zero. Indeed any additional rational divisor persisting on a period ball would have all its continuations of type $(1,1)$ and generate a nonzero subsystem, which cannot contain the holomorphic line. Remove the countably many proper Hodge loci for the remaining vectors. The isomorphism of Lemma~\ref{lattice} gives the same conclusion for $L_-$. The self-correspondence commutes with monodromy, so is scalar on each block, with eigenvalue $s$ on the first and $-s$ on the second. The components of the maps from $L_\pm$ to the respective visible divisor spaces vanish at a very general point, hence everywhere by flatness. The identities for the actions and the cross map on the entire $L_\pm$ extend for the same reason. In particular $L_+\to L_-$ stays an isomorphism at a jump.
\end{proof}

\begin{proposition}\label{contact}
On the smooth parameter open, a fixed nonzero linear functional on the first block cannot vanish on a local period vector to order greater than three. The same holds after unramified base change and for the corresponding block of the partner.
\end{proposition}
\begin{proof}
The period coordinates, up to a common nonvanishing local factor and constant changes of basis, are all four products of solutions of the two Gauss equations. This follows from \eqref{tensors} and the product form in Lemma~\ref{map}. Remove the first derivative locally in each equation, giving $f''=p f$ and $g''=q g$. For the equation with coefficients $f''+B f'+C f=0$ the potential is $B'/2+B^2/4-C$. Substituting the two triples of parameters gives
\begin{equation}\label{pq}
           p-q=\frac{1}{48}\left(\frac1{(1-t)^2}-\frac1{t^2}\right).
\end{equation}
In particular it does not vanish on the parameter open. For $h=fg$ the first four jets are
\begin{align*}
 h&=fg,\qquad h'=f'g+fg',\\
 h''&=(p+q)fg+2f'g',\\
 h'''&=(p'+q')fg+(p+3q)f'g+(3p+q)fg'.
\end{align*}
The coefficient matrix on $fg,f'g,fg',f'g'$ has determinant $-4(p-q)$, nonzero because $t=1/2$ is excluded. Fundamental solution matrices are also invertible. This proves the assertion since the partner is related by the fixed flat isomorphism of Lemma~\ref{lattice}.
\end{proof}

\begin{lemma}\label{CM}
Only finitely many parameters of the smooth open have $L_-$ of CM type, meaning that its Mumford--Tate group is commutative.
\end{lemma}
\begin{proof}
Write $\mathcal A_g$ for the moduli space of principally polarized abelian varieties of dimension $g$. We use the Andr\'e--Oort theorem in the form that an irreducible algebraic curve in $\mathcal A_g$ containing infinitely many CM points is special \cite[Theorem~5.2]{ao}. Let $J$ be the primitive factor of the Jacobian of $C_t$ defined up to isogeny by the rational projector for exact order $24$. Its first cohomology is the sum of the eight primitive eigenspaces, so $\dim J=8$. Take the image of an integral multiple of the projector and the induced polarization. After a finite base change one can quotient by a maximal isotropic subgroup of the polarization kernel and impose level structure. This gives a principally polarized family with the same rational variation.

Suppose $L_-$ is CM. Then $L_+$ is CM by the flat isomorphism. Take the joint Mumford--Tate group of $H^1(J)$ and $L_+$. Its projections are the respective Mumford--Tate groups, and its derived group acts trivially on $L_+$. The correspondence and deck operators are Hodge maps, so their complex linear combinations intertwine the complexified joint group. By \eqref{tensors} the derived group therefore acts trivially on both tensor products. A pair acting trivially on a tensor product of nonzero spaces consists of reciprocal scalars. A connected semisimple group has no nontrivial characters, so it acts trivially on all four factors and on their duals, the negative characters under cup product. Hence $J$ is CM.

The Zariski closure of the moduli image in $\mathcal A_8$ is an irreducible curve, since the varying periods preclude a constant abelian family at fine level. We use the description of a special curve as the image of a one-dimensional Shimura subdatum up to a Hecke translate. At fine level the rational first cohomology comes from the defining symplectic representation \cite[\S\S5--6]{milne}. The connected real algebraic monodromy group on $H^1(J)$ maps jointly onto the two projective unitary groups of $V_1,V_7$ at the Lie algebra level. Indeed the Hermitian signatures are $(1,1)$ by the Hodge numbers and polarization. Its image lies in the product of these real forms and has full complexified Lie algebra by Lemma~\ref{mon}. The solvable radical has zero image in this semisimple quotient. A semisimple Levi subgroup thus has real rank at least two.

If the image closure were a special curve, a connected Shimura subdatum defining that curve, with a level change and translate if necessary, would give a generically finite parametrization. Pull back to this parametrization over a dense open and take a connected component dominating the base. The rational variation is then the pullback of the representation of that subdatum, up to isogeny. Its connected monodromy is consequently contained in the defining real group, up to conjugacy. A connected semisimple subgroup must lie in its derived group. This derived group has real rank one. In fact the noncompact part of the adjoint group acts on the one-dimensional Hermitian symmetric domain with compact stabilizer. The domain is a disc, whose connected automorphism group is $\mathrm{PSL}_2(\mathbb R)$. The kernel is compact, and the central isogeny from the derived group does not change real rank. The contradiction is unchanged by the finite base change. Thus the closure is not special. Hence the curve contains only finitely many CM points. The nonconstant moduli map has finite fibres.
\end{proof}

\section{The quadratic space of the partner}\label{space}

Write $\Phi_\pm$ for the $E$-forms on $L_\pm$ determined by taking trace, using the self-adjoint action of Lemma~\ref{lattice}. A rational pairing with self-adjoint $E$-action recovers its $E$-valued form by testing against every element of $E$ via the nondegenerate trace pairing. The cross correspondence intertwines the two actions by its effect on the holomorphic line and then by flatness. For all $b\in E$ we have $(f(bx),f(y))=(bx,e y)$ by Lemma~\ref{lattice}. Thus $\Phi_-\simeq (2+s)\Phi_+$.

\begin{lemma}\label{match}
Both $E$-determinants have square class $3$. At $3$ the rational trace $L_+$ has Witt index two and $L_-$ is split. At $2$ the trace $L_-$ has Witt index two and $L_+$ is split. At every other finite place both traces are split.
\end{lemma}
\begin{proof}
We write $\langle d_1,\dots,d_n\rangle$ for a diagonal form and use determinants modulo squares. At a finite place $v$ the Hasse invariant is the product of the Hilbert symbols $(d_i,d_j)_v$ for $i<j$. We use local classification by dimension, determinant and Hasse invariant, Hilbert reciprocity, and the local-global theorems for representation and isometry \cite[\S6.1 and \S\S7.3--7.4]{sp}. In particular, scaling a four-space of determinant $\delta$ by $b$ multiplies its Hasse invariant by $(b,\delta)_v$, by expanding the six symbols.

We give a lattice argument for the discriminant of \cite[Theorem~4]{pair} to control the local forms as well. Both $L_\pm$ have signature $(2,6)$ and square rational determinant by Lemma~\ref{lattice} and unimodularity of the K3 lattice. The distinguished block has signature $(2,2)$ and the second is negative definite of rank four, since the positive period plane is in the first. At every odd prime other than $3$ the integral span of the fibre, section and the indicated components has unit determinant. Hence its integral perpendicular is unimodular there. It is stable under $\Z[s]=\cO_E$ since it is the intersection of integral cohomology with a rational space preserved by the integral cycle for $s$ at the very general fibre. At a prime unramified in $E$ the trace dual of the ring of integers is the ring itself. Testing the integral trace pairing against all multiples by that ring identifies the integral dual of the lattice with its dual for the $E$-pairing. This gives unimodularity at every place above the prime. In particular the local $E$-determinant has even valuation and the Hasse invariant is $+1$ by unit diagonalization.

Let $\delta=\det_E\Phi_-$ modulo squares. It is totally positive by the signatures and its norm is a square since the trace determinant differs by $\operatorname{disc}(E)^4$. The prime $3$ is inert and the unique dyadic prime has norm $2$, so the dyadic valuation is even. The ring $\Z[s]$ is norm Euclidean by rounding both coefficients in the basis $1,s$. Its totally positive units are squares, since $1+s$ has norm $-1$ and the unit rank is one. Hence $\delta$ is $1$ or $3$.

At $3$ the trace form $L_-$ is split, whereas $L_+$ is not. Here are details. The full K3 lattice over $\Q_3$ is split by its unimodular reduction. For $N_+$ the two $D_4$ terms together are split. The two $A_2(-1)$ terms give two copies of $\langle-2,-6\rangle$, anisotropic together by reduction in the two valuation parities. For $N_-$ diagonalizing the $E_6(-1)$ term gives
\[
             \langle-2,-3/2,-4/3,-5/4,-6/5,-1/2\rangle
\]
using a chain of length five with the extra node attached to its middle. Together with $\langle-2,-6\rangle$ from $A_2(-1)$, the two residue forms each have dimension four and square determinant, so are split. The $D_4(-1)$ term is also split. This proves the assertions at $3$. At the other odd primes both rank-eight forms are unimodular with square determinant, hence split. For dimension eight and square determinant the split Hasse invariant is $+1$ at every finite place. A nonsplit eight-space of square determinant over a finite completion has Witt index two. Indeed the anisotropic part has dimension at most four \cite[Theorem~5.31]{sp}, and in index three the remaining binary determinant would be minus a square, forcing another plane. The real invariant is $-1$ for signature $(2,6)$. The assertions at $2$ follow by reciprocity and the local classification.

Finally if $\delta$ were square then multiplying a four-space of this determinant by $e$ would preserve all Hasse invariants, since the change is $(e,\delta)_v$ in Hilbert symbol notation. The signatures are unchanged. The two $E$-forms would be isometric by Hasse--Minkowski, contradicting the different traces at $3$. This proves the lemma.
\end{proof}

\begin{proposition}\label{ternary}
Fix a prime $p\equiv7\bmod 24$ and a totally positive generator $m$ of a prime over $p$. One may take
\[
       W_p=\langle-3m\rangle^\perp\subset\Phi_+,\qquad
       e W_p=\langle-3em\rangle^\perp\subset\Phi_- .
\]
Here the perpendicular is to any line of the given norm. These spaces satisfy the first assertion of Theorem~\ref{main}.
\end{proposition}
\begin{proof}
The prime splits by the supplementary law for $2$, and a totally positive generator exists by the unit of norm $-1$. Thus $N(m)=p$. The line of norm $-3m$ exists since $\Phi_+\perp\langle3m\rangle$ is indefinite at each real place and isotropic at every finite place by dimension five. Apply Hasse--Minkowski \cite[Theorems~5.31 and~6.1]{sp}. The space $\Phi_+$ is anisotropic over $E$ by its definite embedding, so this gives a representation of $-3m$. Witt cancellation gives uniqueness up to isometry. The partner statement follows by scaling.

The trace of the removed line is binary with determinant class $2p$, respectively $4p$, since the field discriminant is $8$. It is hyperbolic at $3$ on the plus side since $-2p$ is a square in $\Q_3$. It is hyperbolic at $2$ on the minus side since $-p\equiv1\bmod8$. Removing this plane from the corresponding space of local index two leaves index one. Meyer's theorem gives the rational lower bound.

At the prime $(m)$ the ambient four-space has unit determinant class $3$ and Hasse invariant $+1$. The determinant of $W_p$ is $-m$ modulo squares. Write $v$ for this place. If the latter space were isotropic it would be $\U\perp\langle m\rangle$ there, and the ambient would be
\[
                       \U\perp\langle m,-3m\rangle .
\]
Its Hasse invariant is $(-1,-3)_v(m,3)_v=-1$, since $3$ is a nonsquare modulo $p$ and $m$ has odd valuation. At primes above other primes $p'\equiv7\bmod24$, all the relevant determinants are units and the ternary form has Hasse invariant $+1$, hence is isotropic there. This distinguishes the similarity types. Dirichlet's theorem supplies infinitely many primes.
\end{proof}

\begin{lemma}\label{explicit}
Formula \eqref{seven} gives the indicated complement for $p=7$.
\end{lemma}
\begin{proof}
Put $a=1+s$, $m=3+s$, $b=3ma=15+12s$ and $B=\langle a,b,-ab,-3\rangle$. We check $mB\simeq\Phi_+$ over $E$. The determinants and real signatures agree. At odd places away from $3,7$ all coefficients are units. At $(m)$ the unscaled Hasse invariant is $-1$. Indeed the only two terms of odd valuation are $b,-ab$, with symbol $(b,a)_v=-1$ since $a\equiv5\bmod (m)$. More explicitly, all cross symbols with the two units multiply to one since $b(-ab)$ has even valuation. Scaling contributes $(m,3)_v=-1$. At the conjugate prime every coefficient is a unit.

At the inert prime $3$, $a$ is a nonsquare unit since its norm is $-1$, whereas $m$ is square since its norm is $7$. The ternary part of $B$ has Hasse invariant $-1$ by the same odd pair calculation, and determinant $-1$ up to squares, a square in $E_3$. Adding the last entry and scaling thus leave invariant $-1$. To see this is the required local invariant, the reference form $\langle1,1,1,3\rangle$ has invariant $+1$ and split trace over $\Q_3$ since $\Tr_{E/\Q}\langle1\rangle=\langle2,4\rangle$ is split there. The trace of $\Phi_+$ is nonsplit by Lemma~\ref{match}. Thus the Hasse invariant of $\Phi_+$ must be $-1$. Reciprocity now fixes the unique dyadic invariant, proving the assertion.
\end{proof}

\section{Intersections and the cubic class}\label{intersect}

\begin{lemma}\label{hits}
For any $E$-line of totally negative norm in $\Phi_+$, the period image of $Y_+$ meets rational orthogonal translates of its perpendicular domain at infinitely many non-CM parameters in $\kk$. The assertion holds also for the partner.
\end{lemma}
\begin{proof}
We give details of the intersection because density in the ambient period domain alone does not imply intersection with a given curve. Compare the approximation by reflections in \cite[\S6.5]{two}. Work in a small marked parameter disc where the period map is immersive and avoid the finite CM set of Lemma~\ref{CM}. At a chosen parameter the oriented positive plane has a negative definite real two-dimensional perpendicular in the distinguished block. Choose a vector of the specified real negative norm in this perpendicular whose period pairing has nonzero derivative. Such a choice exists because the period derivative modulo the period line is a nonzero vector in the complexified perpendicular.

The orbit of the original vector under the $E$-linear orthogonal group over $E$ is dense in this real norm locus. Indeed a real isometry taking it to the chosen vector is a product of reflections. Approximate their nonisotropic vectors by $E$-vectors. The period pairing is holomorphic in the local parameter and real analytic in the test vector. Its nonzero derivative in the parameter is invertible as a real map to $\C$. The implicit function theorem gives nearby simple zeros for all sufficiently close translates. Repeating at every point gives density in the disc. For a fixed translate the local pairing is not identically zero by Proposition~\ref{contact}, so these intersections are isolated.

At a zero, the entire rational $E$-line is of type $(1,1)$ since the period lies in the distinguished block and the actions are self-adjoint. Lefschetz $(1,1)$ gives an extra plane of divisors over $\Q$. A second independent $E$-line of divisors in $L_+$ would leave transcendental dimension at most two over $E$. Its weight-zero Hodge group would then lie in the restriction of scalars of a commutative special orthogonal group. This would make the whole $L_+$ of CM type, contrary to the choice of disc. Thus the perpendicular is precisely $T(Y_+)$ and the Picard number is $16$.

For clarity, the Hodge endomorphism algebra of $T(Y_+)$ is a field \cite[Theorem~1.5.1]{zarhin}. This also follows by simplicity and injection into $\C$ by the action on the holomorphic line. It contains $E$ and its degree divides six. If larger, it would have degree six, so $T(Y_+)$ would have rank one over it. The Mumford--Tate group would centralize this field and lie in its multiplicative torus, again giving CM. Thus the field is $E$.

To see algebraicity of the parameters, take a geometrically irreducible parameter curve over $\kk$ as above. All its complex points outside $\kk$ factor through the generic point and are conjugate under $\operatorname{Aut}(\C/\kk)$. Indeed the induced isomorphism of copies of the function field extends to $\C$ by completing transcendence bases and passing to algebraic closures. Such conjugation preserves the geometric Picard number, for instance by functoriality of the Picard scheme and its identity component. There are nonalgebraic points of the very general rank $14$ by Lemma~\ref{mon} and countability of $\kk$. Every jump therefore lies over $\kk$. The flat isomorphism, which multiplies the form by $e$, proves the partner assertion.
\end{proof}

\begin{lemma}\label{trace}
At every non-CM jump to Picard number $16$ on the chosen open the relative cubic volume space is algebraic for each sign.
\end{lemma}
\begin{proof}
Put $Y=Y_+$ at the jump and $C=C_t$. By the divisor argument in Lemma~\ref{hits} the extra divisors form one negative $E$-line. The construction below only uses this line and the two projected correspondences. In particular it applies regardless of which rational translate produces the jump. Use coefficients in $K_0=\Q(\zeta_{24})$ for cycles. For $j$ prime to $24$ let $P_j=24^{-1}\sum_{k=0}^{23}\zeta_{24}^{jk}(\rho^k)^*$ where $\rho$ acts by $y\mapsto\zeta_{24}y$. This projects to the deck eigenvalue $\zeta_{24}^{-j}$. It is a $K_0$-linear combination of graphs of deck transformations and kills $H^0$ and $H^2$. With $\Gamma$ from Lemma~\ref{map} form
\[
 F=(P_1\otimes P_7)\circ\Gamma,\qquad
 F^-=(P_{-1}\otimes P_{-7})\circ\Gamma.
\]
Write $A=V_1$, $B=V_7$. By Lemma~\ref{mon}, $F$ identifies the distinguished block $L_\sigma$ of $L_+$ with $A\otimes B$ and kills the other block. In rational Betti bases $F^-$ has conjugate coefficients since $\Gamma$ is rational. Ordinary complex conjugation fixes $s$, so $F^-$ identifies the \emph{same} distinguished block with $V_{-1}\otimes V_{-7}$, the dual via cup products, and kills the other block.

Transport the intersection form to $A\otimes B$. Up to a nonzero scalar it is the polar form of the determinant on two by two matrices. Indeed the product of the two special linear groups in Lemma~\ref{mon} has a unique invariant bilinear form up to scalar, the product of the two alternating forms. The intersection pairing is nondegenerate on this block by self-adjointness of $s$. Further,
\[
                  (x,y)\longmapsto \langle F x,F^- y\rangle_{C^2}
                  \qquad (x,y\in L_\sigma)
\]
is a nondegenerate monodromy invariant pairing by perfect duality and the two isomorphisms. It is proportional to the same form. These comparisons use monodromy on the entire open and hence hold at the jump.

Take a rational divisor $v$ representing a nonzero vector on the extra $E$-line. Choose bases of $A,B$ and write $A\otimes B=\operatorname{Hom}(B^\vee,A)$. Let $D=Fv$ and let $D^\sharp$ be the covector obtained from the divisor $F^-v$ using the two curve pairings. The distinguished component of $v$ has nonzero norm since the line is totally negative. Thus $\det D\ne0$. With $D:B^\vee\to A$ the covector $D^\sharp:A\to B^\vee$ is proportional to $\operatorname{adj}D$ by the preceding pairing, with nonzero scalar. Indeed the coefficient of $t$ in $\det(D+tM)$ is $\Tr(M\operatorname{adj}D)$. A single K\"unneth sign in the product pairing is absorbed in this scalar.

The distinguished transcendental space is identified with $D^\perp$ for the determinant pairing, and $M\mapsto M D^\sharp$ carries it isomorphically to the traceless endomorphisms of $A$. The form
\begin{equation}\label{traceformula}
          \Tr\big((M_1D^\sharp)[M_2D^\sharp,M_3D^\sharp]\big)
\end{equation}
is alternating by cyclicity and nonzero. In the normalization $D^\sharp=\operatorname{adj}D$, its value at $\operatorname{diag}(1,-1)D,E_{12}D,E_{21}D$ is $2(\det D)^3$, with $E_{ij}$ the elementary matrices.

Here is a cycle realizing the contraction. Let $\pi_T$ be the rational algebraic projector onto $T(Y)$ given by subtracting from the diagonal the two point projectors and the divisor projector formed with the inverse intersection matrix. On
\[
                  Y^3\times\prod_{i=1}^3(C_{A_i}\times C_{B_i})
\]
all six curves are copies of $C$. Pull back $F\circ\pi_T$ to each triple $(Y_i,C_{A_i},C_{B_i})$ and $F^-v$ to each pair $(C_{A_{i+1}},C_{B_i})$, with indices modulo three. Push the product of these six pullbacks to $Y^3$. It has codimension $3\cdot2+3\cdot1-6=3$. On testing against three surface inputs, integration on $C_{B_i}$ pairs the $B$ leg of $M_i$ with the corresponding leg of $D^\sharp$, and integration on $C_{A_{i+1}}$ pairs its other leg with the next matrix. This yields
\[
          \pm\Tr(M_1D^\sharp M_2D^\sharp M_3D^\sharp).
\]
The sign is common to all inputs since every curve leg has degree one. Subtract the pullback interchanging the last two \emph{surface} factors. The inputs on the surfaces have degree two, so no new sign enters. This gives \eqref{traceformula} up to that same sign.

By $\pi_T$ and the character projections this cycle is supported in cohomology on the distinguished transcendental block in all three slots. Indeed the two embedding spaces are orthogonal and $F$ is zero on the other one. The intersection pairing identifies the alternating trilinear form with its volume tensor. More explicitly, the cup pairing on the three-dimensional distinguished transcendental space is nondegenerate, so the induced isomorphism with the dual identifies the third exterior powers. The cycle is already projected in all three surface factors, so there are no other K\"unneth components to remove. Apply $\zeta_{24}\mapsto\zeta_{24}^5$ to the cycle coefficients alone. This sends $s=\zeta_{24}^3+\zeta_{24}^{-3}$ to $-s$, so the second nonzero tensor spans the other embedding line. The two classes span the relative determinant after scalar extension. All the cycles used with coefficients in $K_0$ are linear combinations of cycles with rational coefficients. If a rational cohomology class belongs to their complex span, its image in the quotient by the rational cycle image is zero after scalar extension and therefore already zero over $\Q$. Hence the entire rational relative determinant is algebraic. The $E$-linear algebraic isomorphism in Lemma~\ref{lattice} transports it to the partner.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Proposition~\ref{ternary} and Lemmas~\ref{hits} and~\ref{trace} for the chosen sign. This gives a polarized K3 surface $X$ over $\kk$ whose transcendental space identifies with the prescribed ternary space, and with algebraic $E$-action and both volume classes in the sense of rational descent above.

\smallskip\noindent
\emph{Dense periods.}
Fix the identification over $E$ and vary it by $\SO(W)(E)$, with $W$ the ternary space for this sign. The orbit of its oriented plane is dense in the distinguished domain. Indeed any real special orthogonal isometry is an even product of reflections. Approximate the reflecting vectors in the distinguished real space by $E$-vectors. The real special orthogonal group is transitive on the union of the two oriented components. Indeed an isometry taking one oriented plane to another can be adjusted to determinant one by a reflection in the perpendicular to the target. In particular both orientations occur in the closure of the rational orbit. Pass to the prescribed level component and retain the points in the polarized open. Equivalently one can work on its covering domain and then project. This countable set is analytically dense. Every such period gives a surface $S$ whose transcendental structure is rationally Hodge isometric to $T(X)$, since the fixed complement is algebraic and the ternary part has no rational $(1,1)$-vector.

\smallskip\noindent
\emph{Isometries and fields of definition.}
Identify the full rational second cohomologies with $\Lambda_\Q$ by markings. Witt extension \cite[Theorem~1.41]{sp} takes the transcendental isometry to a rational isometry on all of $H^2$. This is Hodge since the two orthogonal complements have type $(1,1)$. By \cite[Theorem~1.1]{buskin} it is algebraic. Its transpose is the inverse, so the $E$-operators and the relative cubic tensors transport algebraically.

We check that the resulting points are algebraic even when the two polarized embeddings differ. Spread $S$, its polarization and the rational correspondence with the fixed $X$ over a smooth geometrically integral base of finite type over $\kk$, through the given complex point. Such a spread is obtained by taking a finitely generated field of definition over $\kk$ and shrinking a model of that field. The correspondence gives a horizontal map of rational local systems, and it is an isomorphism everywhere since it is so at the given point. It respects Hodge structures by algebraicity. The source is constant, hence the marked periods of the targets are locally constant. Local Torelli \cite[Chapter~6, Proposition~2.8]{huy} gives a constant polarized moduli map, so specialization at a $\kk$-point of the base gives the same polarized surface. Level choices are finite and defined over $\kk$ above this point. The map from the selected period curve to polarized moduli with level is algebraic over $\kk$ and nonconstant on each component by the domain inclusion. It has finite fibres, so the original curve point is also over $\kk$.

\smallskip\noindent
\emph{All powers and descent.}
The Hodge tensors in $T(S)^{\otimes2}$ correspond to $E$ under the K3 pairing. The diagonal, points, divisors and the transported operators realize them by cycles. Together with the two-dimensional rational cubic space, these give every transcendental Hodge tensor under tensor products and permutations by \cite[Lemma~2.15 and Theorem~2.16]{va}. The other K\"unneth factors are generated by points, unit classes and divisors. Thus rational Hodge holds on every power.

Let $K$ be any number field of definition of $S$ inside $\C$ and let $\ell$ be a prime. The K3 Mumford--Tate theorem of Tankeev \cite{tankeev} (see also Andr\'e \cite{andre} and the formulation in \cite[Theorem~12]{charles}) identifies the connected algebraic monodromy group on $H^2(1)$ with the scalar extension of its Mumford--Tate group under comparison. One may pass from $H^2$ to $H^2(1)$ using the inverse of the Tate line spanned by a polarization. The twist makes this a weight-zero structure, and K\"unneth expresses $H^{2r}(S^n)(r)$ as a sum of tensor powers of $H^2(1)$ with trivial factors. Invariants of the connected group therefore come by scalar extension from the rational Hodge classes just treated. Indeed for a rational representation the invariants are the kernel of the difference between the coaction and $v\mapsto v\otimes1$. Formation of this kernel commutes with extension of scalars. They are spanned by algebraic classes, which can be taken over $\bar K$ by spreading and specializing on the constant variety. Indeed the classes of such a family of cycles are constant on each connected parameter base.

For any finite extension $K'/K$ the identity component is unchanged by restriction to its finite-index Galois subgroup. Express a $K'$-invariant class in this span, choose a common finite Galois extension of $K'$ defining the finitely many cycles, and apply normalized trace to each cycle. The average fixes the class and gives an expression by cycles over $K'$ with $\Q_\ell$ coefficients. Explicitly, for the finite Galois extension $M/K'$ and base change map $p$, normalized trace is $[M:K']^{-1}p_*$ and base change of this cycle gives the Galois average. This proves the stated Tate assertion.
\end{proof}

\begin{corollary}\label{secondseven}
Put $u=s-1$. The form
\[
              T_1=\langle 3u,\,2u(3-s),\,-1\rangle_E
\]
of \cite[Theorem~4(b) and \S7.2(2)]{pair} and its partner $eT_1$ occur at non-CM Picard-number-$16$ specializations of \eqref{ell} over $\kk$, up to $E$-isometry. They satisfy the two local index conditions of Theorem~\ref{main} and the same all-powers conclusions.
\end{corollary}
\begin{proof}
The space $\langle 3u,u,-1,-1\rangle$ is isometric to $\Phi_+$. Its signatures and determinant class agree. The odd local Hasse invariants are $+1$ away from $3$, and at $3$ the symbol $(3u,u)_v$ is $-1$ because $N(u)=-1$ and $3$ is inert. This agrees with the calculation in Lemma~\ref{explicit}. Reciprocity fixes the dyadic invariant. In the middle binary summand the vectors $(1,s)$ and $(2,us)$ are orthogonal of norms $-(3-s)$ and $2u(3-s)$, respectively. The removed line has trace determinant class $14$, and its multiple by $e$ has trace determinant class $28$. As in Proposition~\ref{ternary} these lines are hyperbolic after trace at $3$ and $2$, respectively. Apply Lemmas~\ref{hits} and~\ref{trace} and the proof of Theorem~\ref{main}. This splitting removes the line of norm $-(3-s)$, whereas \eqref{seven} removes one of norm $-3(3+s)$. Their ratio $3(3+s)^2/7$ is nonsquare at the prime above $3$. Thus the two complements have distinct determinant classes. This gives geometric occurrence up to rational orthogonal translation. It makes no assertion about a fixed integral marking.
\end{proof}

We can describe all the pairs obtained by this method. Write $E_{++}^\times$ for the totally positive elements and $N$ for the norm to $\Q$.

\begin{proposition}\label{classes}
Fix the two actions of $E$ in Lemma~\ref{lattice} and the order of the signs. The map
\[
 a\longmapsto (W(a),eW(a)),\qquad
 W(a)=\langle-a\rangle^\perp\subset\Phi_+
\]
gives a bijection from $E_{++}^\times/E^{\times2}$ to the ordered pairs of $E$-isometry classes of transcendental quadratic spaces occurring at non-CM Picard-number-$16$ jumps of \eqref{ell} on our open. Each pair occurs at an analytically dense set of parameters in $\kk$ on this open. The all-powers conclusions hold at every such jump and on dense sets as in Theorem~\ref{main} for the two corresponding period curves.

Both rational trace forms have Witt index one if and only if
\[
                  -2N(a)\in \Q_3^{\times2}
       \qquad\text{and}\qquad -N(a)\in\Q_2^{\times2}.
\]
\end{proposition}
\begin{proof}
As in Proposition~\ref{ternary}, $\Phi_+\perp\langle a\rangle$ is locally isotropic everywhere and $\Phi_+$ is anisotropic over $E$. Thus the line exists, and its complement is well defined up to isometry. Its determinant class $-3/a$ recovers the square class of $a$. Lemma~\ref{hits} gives occurrence, with density by taking the initial disc in any open set away from the finite CM and ramification loci. Conversely at such a jump the extra divisors in $L_+$ form a two-dimensional rational subspace stable under $E$, by Lemma~\ref{mon} and horizontality of the self-correspondence. This is an $E$-line, negative at both real places since the divisor complement to $N_+$ is negative definite. The cross correspondence gives the indicated partner. Lemma~\ref{trace} and the proof of Theorem~\ref{main} apply to each of these lines.

The binary traces of the removed lines have determinant classes $2N(a)$ and $4N(a)$. At every split finite place of the corresponding eight-space the six-space has index at least two by intersection with an isotropic four-space. At the single remaining finite place for each sign, respectively $3$ and $2$ by Lemma~\ref{match}, the ambient index is two. Removing a hyperbolic plane leaves index one. Conversely, if the six-space has index one, its anisotropic part has dimension four and square determinant by \cite[Theorem~5.31]{sp}. Its determinant is therefore minus a square after restoring one hyperbolic plane. Since the ambient determinant is square, the binary trace also has determinant minus a square and is hyperbolic. This gives the two tests. Finally each rational six-space has a hyperbolic plane by Meyer. If the local index is at least two everywhere, including at infinity, Hasse--Minkowski applied to the remaining four-space gives a second rational plane.
\end{proof}

\section{Limits of this construction}\label{limit}

An obstruction at a third finite place can exclude a period curve altogether. For example, take the $E$-space
\[
  W_*=\langle a_*,b_*,-a_*b_*\rangle,\qquad
                  a_*=2s-1,\quad b_*=3s-1.
\]
It has the required signatures since $a_*,b_*$ are positive at $\sigma$ and negative at $\sigma'$. Over $\Q_{17}$ the trace form is the orthogonal sum of its two local ternary forms. Modulo $17$ the two roots for $s$ are $6,-6$. At the first, $a_*$ reduces to the nonsquare $11$ and $b_*$ has valuation one. At the second, $a_*,b_*$ reduce to squares $4,15$, so this summand splits as a plane and $\langle1\rangle$. The residual four-space after removing that hyperbolic plane has two anisotropic residue forms $\langle1,11\rangle$ and a unit times $\langle1,-11\rangle$. Here $-1$ is square modulo $17$ and $11$ is nonsquare. The two anisotropic binary reductions force anisotropy of the four-space. In a primitive isotropic vector, reduction modulo $17$ first forces both unit-coefficient coordinates to be divisible by $17$. Division of the equation by $17$ and reduction then force the other two coordinates to be divisible by $17$ as well. Thus the trace has index one. The multiplier $e$ is a square at both places, with residues $8,13$, so gives the same obstruction. Both $L_\pm$ are split at $17$ by Lemma~\ref{match}. Any six-subspace would meet a totally isotropic four-space in dimension at least two. Consequently neither trace can occur as such a subspace. This excludes the proposed isometric transfer, including rational scalings.

Even on the curves covered by Theorem~\ref{main}, Proposition~\ref{contact} prevents following a fixed translated hyperplane to arbitrary order along the auxiliary pencil. The period pairing cannot vanish modulo the fourth power of a local parameter at a smooth point of the chosen open. This statement concerns unramified parameters and a fixed flat functional. It places no bound on deformations of other cycles. In the opposite direction, a countable dense set on a curve can be a union of isolated points, and the cycles constructed above can vary with the point. Density alone does not give a cycle on the generic fibre of a target period curve.

\paragraph{Verification and acknowledgments.}
The accompanying \texttt{anc/check.py} checks rational identities, the differential equations and the matrix contraction. The independent \texttt{anc/forms.py} computes trace forms and Hilbert symbols for the examples, including the dyadic place. The script \texttt{anc/points.py} checks the trace on $5{,}732$ complete eight-sheet fibres over two finite fields. These computations do not verify the global geometric arguments. Run the three scripts with Python~3 and assertions enabled. The first uses SymPy~1.14 and the other two use the standard library.

I thank Roy van Rijn for suggesting the determinant question for K3 powers. I used OpenAI Codex (GPT-6) extensively to develop the arguments, write the text, check references and run computations. Separate AI agents reviewed the proofs. These checks do not constitute external peer review or formal verification.

\par
\begingroup\small\raggedright

\endgroup
\end{document}